\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{cite}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[a4paper,textwidth=14.5cm,textheight=23.1cm,centering,footskip=32pt]{geometry}
\usepackage[colorlinks=true,linkcolor=red,citecolor=blue,urlcolor=blue,bookmarks=false]{hyperref}
\renewcommand{\baselinestretch}{1.1}
\allowdisplaybreaks
\ifdefined\stockheight\fi

\makeatletter
\def\rightharpoonfill@{\arrowfill@\relbar\relbar\rightharpoonup}
\newcommand\rbjt{\mathpalette{\overarrow@\rightharpoonfill@}}
\makeatother
\newcommand{\rr}{\rbjt{r}}

\newtheorem{conjecture}{Conjecture}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\newtheorem{claim}{Claim}

\begin{document}
\title{Oriented Ramsey numbers of binary outbranchings}
\author{Junying Lu$^1$ and Yaojun Chen$^{2,}$\thanks{Corresponding author. Email: yaojunc@nju.edu.cn.}\\[2mm]
{\small $^1$School of Mathematics and Statistics, Nanjing University of Science and Technology,}\\[-1mm]
{\small Nanjing 210094, P.R. China}\\
{\small $^2$School of Mathematics, Nanjing University, Nanjing 210093, P.R. China}}
\date{}

\maketitle

\begin{abstract}
For an oriented tree $T$, the oriented Ramsey number $\rr(T)$ is the least positive integer $N$ such that every tournament of order $N$ contains a copy of $T$. A binary outbranching is a rooted tree with all arcs directed away from the root and at most two children per vertex.
Let $B_d$ be the rooted tree with two children at each nonleaf, all leaves at distance $d$ from the root and all arcs directed away from the root.
Mycroft and Naia~(RSA,~2018) conjectured that $\rr(B_d)=2^{d+1}-1$ for sufficiently large $d$.
We confirm this conjecture for every $d\geq2$.
More generally, we show that $\rr(T)=n$ for every binary outbranching $T$ of order $n\geq4$ in which each vertex $v$ has two children whose subtrees differ in order by at most one whenever the subtree rooted at $v$ has at least four vertices.
We also show that for every $n\geq4$, there are at least $2^{n/30}$ pairwise nonisomorphic binary outbranchings $T$ of order $n$ and height at most $\lfloor\log_2 n\rfloor+1$ with $\rr(T)=n$.

\end{abstract}

\section{Introduction}

All graphs and digraphs in this paper are finite.
The order of a digraph is the number of its vertices. An oriented graph is a digraph containing no pair of opposite arcs.
A tournament is an orientation of a complete graph.
For an oriented graph $H$, the \emph{oriented Ramsey number} $\rr(H)$ is the least positive integer $N$ such that every tournament of order $N$ contains a copy of $H$.
Let $TT_n$ denote the transitive tournament of order $n$.
A classical result of Stearns \cite{Stearns} states that $\rr(TT_n)\leq 2^{n-1}$.
Since every acyclic oriented graph $H$ of order $n$ is a subdigraph of $TT_n$, we have $n\leq\rr(H)\leq 2^{n-1}$.
On the other hand, no transitive tournament contains a directed cycle.
Consequently, $\rr(H)$ exists if and only if $H$ is acyclic.

R\'edei \cite{Redei} proved that every tournament contains a directed Hamiltonian path.
Equivalently, $\rr(P)=n$ for the directed path $P$ of order $n$.
An oriented path is \emph{antidirected} if it contains no directed path of length two.
Havet and Thomass\'e \cite{HTpath} later proved that $\rr(P)=n$ for every oriented path $P$ of order $n$ except the antidirected paths of orders $3$, $5$ and $7$.
In contrast, the \emph{out-star} $S$ of order $n\geq3$ with all arcs directed away from its center satisfies $\rr(S)=2n-2$.
In 1971, Sumner conjectured that $2n-2$ is the largest possible value of $\rr(T)$ among all oriented trees $T$ of order $n\geq2$ (see K\"uhn, Mycroft and Osthus \cite{KMO}).

In 1991, H\"aggkvist and Thomason \cite{HaTh} obtained the first linear upper bound on $\rr(T)$.
K\"uhn, Mycroft and Osthus \cite{KMO} subsequently proved Sumner's conjecture for sufficiently large $n$.
More recently, Ai and Lian \cite{AiLian} proved that every oriented tree $T$ of order $n\geq2$ satisfies $\rr(T)\leq\lceil(18n-23)/7\rceil$.

\goodbreak
Note that the out-star has maximum degree $n-1$.
A much smaller upper bound on $\rr(T)$ is possible when the maximum degree of $T$ is bounded independently of $n$, as shown by the following theorem.
\begin{theorem}[K\"uhn, Mycroft and Osthus \cite{KMOapprox}]\label{thm:degree}
Let $\Delta$ be a positive integer and let $\varepsilon>0$.
For sufficiently large $n$, every oriented tree $T$ of order $n$ and maximum degree at most $\Delta$ satisfies $\rr(T)\leq (1+\varepsilon)n$.
\end{theorem}

Consequently, the trivial lower bound $\rr(T)\geq n$ is asymptotically sharp for oriented trees $T$ of order $n$ and bounded maximum degree.
As noted above, every oriented path of order at least eight attains this bound.
It is therefore natural to ask for which oriented trees $T$ of order $n$ we have $\rr(T)=n$.
Such a tree $T$ is called \emph{unavoidable}.
Clearly, every tournament of order $n$ contains $T$ as a spanning subdigraph.

Mycroft and Naia \cite{MN} proved a conjecture of Bender and Wormald \cite{BW} that almost all labelled oriented trees are unavoidable.
Their embedding theorem requires an oriented tree of order $n$ to have linearly many vertices of indegree zero.
It is therefore of interest to consider oriented trees in which the number of such vertices is bounded independently of $n$.
In fact, even when there is exactly one vertex of indegree zero, there are unavoidable oriented trees of every order, as R\'edei's theorem on directed paths shows.
An oriented tree with exactly one vertex of indegree zero is called an \emph{outbranching}.
This vertex is called the \emph{root}, and all arcs are directed away from it.
A vertex with no children is called a \emph{leaf}.

Among outbranchings of order $n\geq3$, the directed path has only one leaf and is unavoidable, whereas the out-star has $n-1$ leaves and attains the bound in Sumner's conjecture.
Havet and Thomass\'e \cite{HTmedian} proved that this bound holds for every outbranching.
Dross and Havet subsequently obtained the following refinement in terms of the number of leaves.

\begin{theorem}[Dross and Havet \cite{DH}]\label{thm:leaves}
Let $T$ be an outbranching of order $n$ with $\ell$ leaves.
Then $\rr(T)\leq n+\ell-1$.
\end{theorem}

The directed path and the out-star attain equality in Theorem \ref{thm:leaves} with $\ell=1$ and $\ell=n-1$, respectively.
For every $n\geq4$, both $\rr(T)=n$ and $\rr(T)=n+1$ are possible when $\ell=2$.
To see this, let $P=(v_1,v_2,\ldots,v_{n-1})$ be a directed path and obtain $T$ from $P$ by adding a new vertex $u$ as a child of either $v_1$ or $v_{n-2}$.
In both cases, the leaves of $T$ are $u$ and $v_{n-1}$.
If $u$ is a child of $v_1$, then $T$ is an oriented path containing the directed subpath $(v_1,v_2,v_3)$.
Since $T$ is not antidirected, $\rr(T)=n$ by the theorem of Havet and Thomass\'e on oriented paths.
If $u$ is a child of $v_{n-2}$, then $\rr(T)\leq n+1$ by Theorem \ref{thm:leaves}.
For the reverse inequality, take an arbitrary tournament of order $n-3$ and a disjoint directed triangle $C$, and direct all arcs between them towards $C$.
Since only $n-3$ vertices lie outside $C$ and no arc leaves $C$, the path $(v_1,\ldots,v_{n-2})$ in any copy of $T$ would end in $C$.
This is impossible since every vertex of $C$ has outdegree one, whereas $v_{n-2}$ has two children.
Hence $\rr(T)=n+1$.
Both trees are \emph{binary outbranchings}, that is, outbranchings in which every vertex has at most two children.
Although they have the same order and the same number of leaves, only the first is unavoidable.
Mycroft and Naia \cite{MN} asked for sufficient conditions for an outbranching to be unavoidable.
They suggested studying the following family of binary outbranchings.
For $d\geq1$, let $B_d$ be the binary outbranching in which every nonleaf has two children and every leaf is at distance $d$ from the root.
There are $2^i$ vertices at distance $i$ from the root for $0\leq i\leq d$, so $B_d$ has order $n=2^{d+1}-1$.

\begin{samepage}
Since the maximum degree of $B_d$ is at most three, we have $\rr(B_d)=n+o(n)$ by Theorem \ref{thm:degree}.
Mycroft and Naia \cite{MN} observed that for sufficiently large $d$, reversing one of the two outgoing arcs at each nonleaf of $B_d$ yields an unavoidable oriented tree.
For $B_d$ itself, they proposed the following conjecture.

\begin{conjecture}[Mycroft and Naia \cite{MN}]\label{conj:binary}
For sufficiently large $d$, $\rr(B_d)=2^{d+1}-1$.
\end{conjecture}
\end{samepage}

Mycroft and Naia further suggested that $d\geq2$ might suffice.
This would be best possible, since $B_1$ is the out-star of order three and $\rr(B_1)=4$.

In this paper, we confirm Conjecture \ref{conj:binary} for every $d\geq2$ by proving a more general result on binary outbranchings.
The \emph{descendants} of a vertex $v$ are the vertices reachable from $v$ by a directed path of positive length.
The subtree rooted at $v$ is induced by $v$ and its descendants.
The \emph{branches} at $v$ are the subtrees rooted at the children of $v$.
Our main result is as follows.

\begin{theorem}\label{thm:balanced}
Let $T$ be a binary outbranching of order $n\geq4$.
Suppose that every vertex with at least three descendants has two branches whose orders differ by at most one.
Then $\rr(T)=n$.
\end{theorem}

Since every nonleaf of $B_d$ has two branches of the same order, Theorem \ref{thm:balanced} yields the following corollary.

\begin{corollary}\label{cor:binary}
For every integer $d\geq2$, we have $\rr(B_d)=2^{d+1}-1$.
\end{corollary}

The \emph{height} of an outbranching is the maximum distance from the root to a leaf.
Clearly, a binary outbranching of order $n$ and height $h$ satisfies $n\leq 2^{h+1}-1$ and hence $h\geq\lfloor\log_2 n\rfloor$.
For every $n\geq4$, this lower bound is attained by an unavoidable binary outbranching.
Indeed, construct a binary outbranching $T$ of order $n$ recursively so that every vertex with at least two descendants has two branches whose orders differ by at most one.
Then $T$ is unavoidable by Theorem \ref{thm:balanced}.
By construction, each branch at a vertex $v$ of $T$ contains at most half the vertices of the subtree rooted at $v$.
If $T$ has height $h$, then following a longest path from the root to a leaf yields $n\geq2^h$ and hence $h=\lfloor\log_2 n\rfloor$.
The following theorem shows that allowing just one more level yields exponentially many nonisomorphic unavoidable binary outbranchings of order $n$.

\begin{theorem}\label{thm:number}
For every integer $n\geq4$, there are at least $2^{n/30}$ pairwise nonisomorphic binary outbranchings $T$ of order $n$ and height at most $\lfloor\log_2 n\rfloor+1$ such that $\rr(T)=n$.
\end{theorem}

\section{An embedding theorem for outbranchings}

For $d\geq2$, deleting the root of $B_d$ leaves two copies of $B_{d-1}$.
Even if we find two disjoint copies of $B_{d-1}$ in a tournament of order $2^{d+1}-1$, the remaining vertex need not have both roots as outneighbors.
There is a further difficulty when $d=2$, since a directed triangle contains no copy of $B_1$.
To prove Theorem \ref{thm:balanced}, we establish the following result on joining two outbranchings at a new root.

\begin{theorem}\label{thm:join}
Let $S$ and $T$ be disjoint outbranchings of orders $s$ and $t$, respectively, where $s\leq t\leq s+1$ and $t\geq2$.
Let $F$ be the outbranching obtained by adding a new root with arcs to the roots of $S$ and $T$.
Suppose that $S$ is binary and that for each $A\in\{S,T\}$, either $A\cong B_1$ or $\rr(A)=|V(A)|$.
Then $\rr(F)=s+t+1$.
\end{theorem}

\subsection{A partition of a tournament}

For vertices $u$ and $v$ of a tournament $G$, we use $u\to v$ to indicate that $(u,v)$ is an arc of $G$.
In this case $u$ dominates $v$, and we call $u$ an inneighbor of $v$ and $v$ an outneighbor of $u$.
A vertex dominates a set of vertices if it dominates each vertex in the set.
Let $N^+(v)$ be the set of outneighbors of $v$ in $G$ and let $d^+(v)=|N^+(v)|$.
A source is a vertex of indegree zero and a sink is a vertex of outdegree zero.
For $U\subseteq V(G)$, let $G[U]$ denote the subtournament induced by $U$.
A triple of vertices is \emph{transitive} if one of its vertices dominates the other two.

Consider Theorem \ref{thm:join} with $s\geq2$.
We would like to use a vertex $x$ as the new root and embed $T$ on a set $Z$ of $t$ outneighbors of $x$.
Suppose that we have embedded $S$ on the remaining set $Y$ with root $y$.
If $x\to y$, it remains to embed $T$ on $Z$.
If $y\to x$, we shall use $y$ as the new root and $x$ as the root of $T$.
To free $y$, we shall shift the images along a path from $y$ to a leaf and move the leaf to an outneighbor in $Z$.
Since the leaf has an inneighbor in $Y$, the following lemma ensures that such an outneighbor exists.

\begin{lemma}\label{lem:partition}
Let $G$ be a tournament of order $2t$ or $2t+1$, where $t\geq2$.
There is a partition of $V(G)$ into $\{x\}$, $Y$ and $Z$ such that $|Z|=t$, $x$ dominates $Z$ and every vertex of $Y$ with an inneighbor in $Y$ has an outneighbor in $Z$.
If $t=3$, we may also require that either $d^+(x)=3$ or $Z$ is transitive.
\end{lemma}

\begin{proof}
Let $H=\{v\in V(G):d^+(v)\geq t\}$.
Since the average outdegree is at least $t-1/2$, the set $H$ is nonempty.

\begin{claim}\label{cl:x}
Some $x\in H$ shares an outneighbor with each of its inneighbors outside $H$.
\end{claim}

Suppose to the contrary that for each $x\in H$ there is a vertex $y_x\notin H$ such that
\[
y_x\to x \quad \text{and} \quad N^+(x)\cap N^+(y_x)=\varnothing.
\]
The vertices $y_x$ are distinct.
Indeed, if $y_x=y_{x'}=y$ for distinct $x,x'\in H$, we may assume that $x\to x'$.
Then $x'$ is a common outneighbor of $x$ and $y$, a contradiction.
Thus we have $|H|$ disjoint pairs $\{x,y_x\}$.
Every vertex outside a pair dominates at least one member of the pair, since the two members have no common outneighbor.
In particular, $y_x$ dominates $x$ and at least one vertex of every other pair.
Hence $|H|\leq d^+(y_x)<t$.

Since $|H|<t$, deleting all the pairs leaves a nonempty tournament on at least $2(t-|H|)$ vertices.
Its average outdegree is at least $t-|H|-1/2$.
Some remaining vertex therefore has at least $t-|H|$ outneighbors in this tournament.
This vertex also dominates at least one member of each deleted pair.
Its outdegree in $G$ is at least $t$, contrary to the fact that all vertices of $H$ have been deleted.
This proves Claim \ref{cl:x}.

Choose $x$ as in Claim \ref{cl:x} and let $Z=N^+(x)$ and $Y=V(G)\setminus(\{x\}\cup Z)$.
Suppose that some $y\in Y$ has no outneighbor in $Z$.
Then $y\to x$ and $N^+(x)\cap N^+(y)=\varnothing$.
By Claim \ref{cl:x}, we have $y\in H$.
All outneighbors of $y$ lie in $\{x\}\cup(Y\setminus\{y\})$, so
\[
t\leq d^+(y)\leq |Y|\leq 2t-|Z|\leq t.
\]
Equality holds throughout, so $|Z|=t$ and $y$ dominates every other vertex of $Y$.
Thus if $|Z|=t$, every vertex of $Y$ with an inneighbor in $Y$ has an outneighbor in $Z$.
In this case $d^+(x)=t$, so the extra condition for $t=3$ also holds.

Suppose now that $|Z|>t$.
By the preceding argument, every vertex of $Y$ has an outneighbor in $Z$.
We move vertices one at a time from $Z$ to $Y$ while preserving this property.
At each step, reserve one outneighbor in $Z$ for each vertex of $Y$ and also reserve the sink of $G[Z]$ if it exists.
As long as $|Z|>t$, the number of reserved vertices is at most $|Y|+1\leq 2t-|Z|+1<|Z|$.
Move any unreserved vertex from $Z$ to $Y$.
Every vertex already in $Y$ retains an outneighbor in $Z$, and the vertex just moved also has one since it was not a sink.
If $t\ne3$, we continue until $|Z|=t$, which proves the lemma in this case.
If $t=3$, we stop when $|Z|=4$.

The last move must leave a transitive triple in $Z$.
Only those vertices of the enlarged set $Y$ that have an inneighbor in $Y$ need an outneighbor in this triple.
At this point $|Y|\leq 2t-|Z|=2$, so there is at most one vertex of $Y$ with an inneighbor in $Y$.
If such a vertex exists, choose one of its outneighbors $z\in Z$.
If no such vertex exists, choose any $z\in Z$.
We shall keep $z$ in the triple.

If $G[Z]$ has a sink, choose any triple containing $z$ that also contains the sink.
The triple is transitive and the omitted vertex dominates the sink.
If $G[Z]$ has no sink, choose two vertices of $Z$ that are both outneighbors or both inneighbors of $z$.
Such a pair exists since there are three vertices other than $z$ in $Z$.
Together with $z$ they form a transitive triple, and the omitted vertex has an outneighbor in the triple since it is not a sink.

Let $w$ be the omitted vertex and move it to $Y$.
Suppose that a vertex $y$ already in $Y$ loses its last outneighbor in $Z$ in this move.
Then $y$ does not dominate $z$, so by the choice of $z$ it had no inneighbor in $Y$ before the move.
As $y\to w$, it still has no inneighbor in the enlarged set.
Since $w$ has an outneighbor in the remaining triple, the resulting partition satisfies all the requirements.
\end{proof}

\subsection{Proof of Theorem \ref{thm:join}}

We use the following two results.

\begin{lemma}[Havet and Thomass\'e \cite{HTpath}]\label{lem:path}
Let $P$ be an oriented path of order $n$.
Then $\rr(P)=n$ unless $P$ is an antidirected path of order three, five or seven.
\end{lemma}

\begin{lemma}[{See Reid \cite{Reid} and DeBiasio et al.\ \cite{DLMT}}]\label{lem:six}
Every tournament of order six can be partitioned into two transitive triples.
\end{lemma}

\begin{proof}[\bfseries Proof of Theorem \ref{thm:join}]
Since $F$ has order $s+t+1$, it suffices to prove that every tournament $G$ of this order contains $F$.
If $s=1$, then $t=2$ and $F$ is an oriented path of order four, so the result follows from Lemma \ref{lem:path}.
We may therefore assume that $s\geq2$.

Suppose first that $G$ has a source.
Use this source as the root of $F$.
If both branches are unavoidable, partition the remaining vertices into sets of orders $s$ and $t$ and embed $S$ and $T$ in the respective sets.
If exactly one branch is isomorphic to $B_1$, embed it first.
This is possible since $s+t\geq5$ and $\rr(B_1)=4$.
The remaining vertices contain the other branch since it is unavoidable.
If both branches are isomorphic to $B_1$, then $s+t=6$.
By Lemma \ref{lem:six}, we can partition these six vertices into two transitive triples, each containing $B_1$.
In each case the source dominates both roots.

Henceforth assume that $G$ has no source.
Since $s+t+1$ is either $2t$ or $2t+1$, choose a partition $\{x\},Y,Z$ as in Lemma \ref{lem:partition}, including its last condition when $t=3$.
Then $|Y|=s$ and $|Z|=t$.
If $G[Y]$ contains $S$, choose a copy of $S$ and let $y$ be its root.
If $G[Y]$ does not contain $S$, then $\rr(S)>s$, so $S\cong B_1$.
In this case $G[Y]$ must be a directed triangle since every transitive triple contains $B_1$.
We then choose any inneighbor $y$ of $x$.
Such a vertex exists since $x$ is not a source, and it lies in $Y$ since $x$ dominates $Z$.

\medskip
\noindent\textbf{Case 1.} $x\to y$.

By our choice of $y$, there is a copy of $S$ in $G[Y]$ rooted at $y$.
It suffices to find a copy of $T$ in $G[Z]$, since $x$ dominates $\{y\}\cup Z$.
If $T$ is unavoidable, this follows from $|Z|=t$.
If $T\cong B_1$, then $t=3$ and $d^+(x)\geq |Z|+1=4$.
Thus $Z$ is transitive by the last condition in Lemma \ref{lem:partition}.
In either case $G[Z]$ contains $T$, so we obtain a copy of $F$ rooted at $x$.

\medskip
\noindent\textbf{Case 2.} $y\to x$.

We use $y$ as the root of $F$ and $x$ as the root of the copy of $T$.
We first find a vertex $z\in Z$ and a copy of $S$ on $(Y\setminus\{y\})\cup\{z\}$ whose root is dominated by $y$.

If $G[Y]$ does not contain $S$, then $S\cong B_1$ and we may label the directed triangle $G[Y]$ so that $y\to v\to w\to y$.
Since $v$ has an inneighbor in $Y$, Lemma \ref{lem:partition} ensures that $v\to z$ for some $z\in Z$.
Now $v$ with children $w$ and $z$ is the required copy of $S$.

If $G[Y]$ contains $S$, consider the chosen copy rooted at $y$.
Starting at $v_0=y$, choose a directed path $(v_0,v_1,\ldots,v_h)$ to a leaf $v_h$ as follows.
If $v_i$ has one child, take that child as $v_{i+1}$.
If $v_i$ has two children, take the child that dominates the other as $v_{i+1}$.
As $S$ is binary, these choices determine the path.
Since $s\geq2$, we have $h\geq1$.
The leaf $v_h$ has an inneighbor $v_{h-1}$ in $Y$, so $v_h\to z$ for some $z\in Z$ by Lemma \ref{lem:partition}.

In the embedding of $S$, replace the images along this path simultaneously according to
\[
(v_0,v_1,\ldots,v_h)\longmapsto(v_1,v_2,\ldots,v_h,z).
\]
All other images remain unchanged.
Since $z\notin Y$, the new images are distinct and cover $(Y\setminus\{y\})\cup\{z\}$.
The arcs of the path are preserved because $(v_1,\ldots,v_h,z)$ is a directed path.
As the path starts at the root and ends at a leaf, every arc of the copy of $S$ with just one end on the path goes from some $v_i$ with $0\leq i<h$ to a child off the path.
By construction, $v_{i+1}$ dominates this child.
The arcs with neither end on the path are unchanged.
Thus we obtain a copy of $S$ rooted at $v_1$, which $y$ dominates, as illustrated in Figure \ref{fig:path}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=9mm,y=9mm,every node/.style={font=\small},
  pt/.style={circle,fill=black,inner sep=1.65pt},
  edge/.style={-{Stealth[length=1.7mm,width=1.25mm]},line width=.55pt,shorten >=1.1pt,shorten <=.5pt},
  add/.style={edge,draw=blue!62!black,dashed},
  used/.style={edge,draw=blue!62!black,line width=.85pt}]
\node[pt,label=above:{$v_0=y$}] (v0) at (0,3.35) {};
\node[pt,label=left:{$x$}] (x) at (-2.35,3.35) {};
\node[pt,label=left:{$w_0$}] (w0) at (-1.25,2.05) {};
\node[pt,label=right:{$v_1$}] (v1) at (1.25,2.05) {};
\node[pt] (a) at (-2.00,.75) {};
\node[pt] (b) at (-.50,.75) {};
\node[pt,label=below:{$w_1$}] (w1) at (.65,.75) {};
\node[pt,label=right:{$v_2$}] (v2) at (2.05,.75) {};
\node[pt,label=right:{$z$}] (z) at (2.05,-.45) {};
\foreach \i/\j in {v0/w0,v0/v1,w0/a,w0/b,v1/w1,v1/v2}
  \draw[edge] (\i) -- (\j);
\foreach \i/\j in {v0/x,v1/w0,v2/w1,v2/z}
  \draw[add] (\i) -- (\j);
\draw[-{Stealth[length=2.5mm]},line width=.9pt] (3.05,1.55) -- (4.25,1.55);
\begin{scope}[xshift=65mm]
\node[pt,label=above:{$v_0=y$}] (r) at (-.55,3.35) {};
\node[pt,label=left:{$x$}] (t) at (-1.95,2.05) {};
\node[pt,label=right:{$v_1$}] (s) at (.50,2.05) {};
\node[pt,label=left:{$w_0$}] (p) at (-.95,.75) {};
\node[pt,label=right:{$v_2$}] (q) at (1.95,.75) {};
\node[pt] (c) at (-1.75,-.45) {};
\node[pt] (d) at (-.15,-.45) {};
\node[pt,label=below:{$w_1$}] (e) at (1.15,-.45) {};
\node[pt,label=below:{$z$}] (f) at (2.75,-.45) {};
\foreach \i/\j in {r/s,s/q,p/c,p/d}
  \draw[edge] (\i) -- (\j);
\foreach \i/\j in {r/t,s/p,q/e,q/f}
  \draw[used] (\i) -- (\j);
\end{scope}
\end{tikzpicture}
\caption{Moving the root of $S=B_2$ from $y$ to $v_1$.
The dashed arcs on the left are used on the right.
Only the root $x$ of $T$ is shown.}
\label{fig:path}
\end{figure}

It remains to embed $T$ with root $x$ on the $t$ vertices of $\{x\}\cup(Z\setminus\{z\})$.
If $T$ is unavoidable, the subtournament on these vertices contains a spanning copy of $T$.
Since $x$ has no inneighbor in this subtournament and every nonroot vertex of $T$ has a parent, the root of this copy must be $x$.
If $T\cong B_1$, then $x$ dominates the two remaining vertices of $Z$ and again serves as the root of $T$.
Since $y$ dominates $x$ and the root of the new copy of $S$, we obtain a copy of $F$ rooted at $y$.
\end{proof}

\section{Binary outbranchings of prescribed order}

\subsection{Proof of Theorem \ref{thm:balanced}}

We argue by induction on $n$.
The root of $T$ has $n-1\geq3$ descendants, so it has two branches whose orders differ by at most one.
Let $s$ and $t$ be their orders, where $s\leq t$.
Since $s+t=n-1$, we have $s=\lfloor(n-1)/2\rfloor$ and $t=\lfloor n/2\rfloor$.
In particular, $t\geq2$.

Let $A$ be either branch and let $m$ be its order.
If $m\leq2$, then $A$ is a single vertex or an arc and is unavoidable.
If $m=3$, then $A$ is either $B_1$ or a directed path, and the latter is unavoidable by Lemma \ref{lem:path}.
If $m\geq4$, every vertex of $A$ has the same descendants and branches in $A$ as in $T$.
In this case $A$ satisfies the hypothesis of Theorem \ref{thm:balanced} and is unavoidable by induction, since $m<n$.
Both branches are binary, so Theorem \ref{thm:join} yields $\rr(T)=s+t+1=n$.
This argument includes the initial case $n=4$, in which the two branches have orders one and two.\hfill$\square$

\clearpage
\subsection{Proof of Theorem \ref{thm:number}}

For $n\geq3$, let $a_n$ be the number of isomorphism classes of binary outbranchings $T$ of order $n$ and height at most $\lfloor\log_2 n\rfloor+1$ such that either $T\cong B_1$ or $\rr(T)=n$.
For $n\geq4$, we must prove that $a_n\geq2^{n/30}$.
For $n=3$, we include $B_1$ because Theorem \ref{thm:join} allows it as a branch.
The only other outbranching of order three is the directed path, which is unavoidable by Lemma \ref{lem:path}.
Both have height at most two, so $a_3=2$.

We first show that $a_n\geq2$ for $4\leq n\leq6$.
For $n=4$ or $5$, orient the edges of a path on $n$ vertices away from a chosen root.
If $n=4$, choose the first or second vertex as the root.
If $n=5$, choose the second or third vertex as the root.
In each case the two heights are three and two, respectively, so the trees are nonisomorphic and both satisfy the height bound.
Each contains a directed path of length two and is therefore unavoidable by Lemma \ref{lem:path}.

For $n=6$, take an arc as one branch at a new root and either of the two outbranchings of order three as the other.
The two trees are nonisomorphic since their branches of order three are nonisomorphic.
Both have height at most three and are unavoidable by Theorem \ref{thm:join}.

For $n\geq7$, let $s=\lfloor(n-1)/2\rfloor$ and $t=\lfloor n/2\rfloor$.
Then $3\leq s\leq t\leq s+1$.
Choose disjoint copies of trees counted by $a_s$ and $a_t$ and add a new root with arcs to their roots.
The resulting binary outbranching $T$ has order $n$ and satisfies $\rr(T)=n$ by Theorem \ref{thm:join}.
Both branches have height at most $\lfloor\log_2 t\rfloor+1$ since $s\leq t$.
As $t=\lfloor n/2\rfloor$, the height of $T$ is at most $\lfloor\log_2 t\rfloor+2=\lfloor\log_2 n\rfloor+1$.

An isomorphism between two such trees maps one root to the other, since the root is the unique vertex of indegree zero.
It therefore preserves the unordered pair of isomorphism classes of the two branches.
If $s<t$, the orders distinguish the two branches, so there are $a_sa_t$ choices.
If $s=t$, we count unordered pairs with repetition since the branches may be isomorphic.
Consequently,
\[
a_n\geq
\begin{cases}
a_s a_t,&\text{if }s<t,\\[2pt]
\binom{a_s+1}{2},&\text{if }s=t.
\end{cases}
\]
Whenever $a_s,a_t\geq2$, the first bound is at least four and the second is at least three.
Since $a_j\geq2$ for $3\leq j\leq6$, it follows by induction that $a_n\geq3$ for every $n\geq7$.

In both cases $a_n\geq a_sa_t/2$, or equivalently $a_n/2\geq (a_s/2)(a_t/2)$.
The identity $(s+1)+(t+1)=n+1$ suggests the stronger bound $a_n/2\geq 2^{(n+1)/30}$ for $n\geq7$.
We prove this bound by induction on $n$.
For $7\leq n\leq14$, we have $a_n/2\geq3/2>\sqrt{2}\geq 2^{(n+1)/30}$.
For $n\geq15$, both $s$ and $t$ are at least seven, so the induction hypothesis yields
\[
\frac{a_n}{2}\geq\frac{a_s}{2}\cdot\frac{a_t}{2}
\geq 2^{(s+1)/30}\cdot 2^{(t+1)/30}
=2^{(n+1)/30}.
\]
Thus $a_n\geq2^{n/30}$ for $n\geq7$.
For $4\leq n\leq6$, the same conclusion follows from $a_n\geq2$.\hfill$\square$

\clearpage
\begingroup
\small
\renewcommand{\baselinestretch}{1.06}\selectfont

\endgroup
\end{document}